\documentclass{amsart}
\usepackage{amssymb,amsmath,comment,microtype}

\newtheorem{Theo}{Theorem}
\newtheorem{Lem}[Theo]{Lemma}
\newtheorem{Prop}[Theo]{Proposition}
\newtheorem{Cor}[Theo]{Corollary}
\theoremstyle{remark}

\newcommand{\N}{\mathcal N}
\newcommand{\F}{\mathbb F_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\hd}{\operatorname{hdim}}
\newcommand{\Spec}{\operatorname{hspec}}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\CC}{\mathcal C}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\dd}{\mathrm d}

\allowdisplaybreaks

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Hausdorff spectrum of the Nottingham group},
  pdfauthor={Yiftach Barnea, Sean B. Lynch, Jan-Christoph Schlage-Puchta, Matteo Vannacci}
}

\begin{document}

\title[Hausdorff spectrum of the Nottingham group]%
  {Hausdorff spectrum of the Nottingham~group}

\author[Y. Barnea]{Yiftach Barnea}
\address[Y. Barnea]{Department of Mathematics,\newline
  \hspace*{\parindent}Royal Holloway, University of London, Egham, United Kingdom}

\author[S. B. Lynch]{Sean B. Lynch}
\address[S. B. Lynch]{School of Science\newline
  \hspace*{\parindent}Westlake University, Hangzhou, China}

\author[J. C. Schlage-Puchta]{Jan-Christoph Schlage-Puchta}
\address[J. C. Schlage-Puchta]{Institut f\"ur Mathematik,\newline
  \hspace*{\parindent}Universit\"at Rostock, Rostock, Germany}

\author[M. Vannacci]{Matteo Vannacci}
\address[M. Vannacci]{Dipartimento di Matematica e Informatica ``Ulisse Dini'',\newline
  \hspace*{\parindent}Universit\`a degli Studi di Firenze, Firenze, Italy}

\maketitle

Let \(p\ge5\) be a prime. Let \(\N\) be the group of series \(f(t)=t+O(t^2)\)
over \(\F\), with multiplication \(fg=f\circ g\). We use the filtration
\(\N_i=\{f:f(t)\equiv t\bmod t^{i+1}\}\), \(i\ge1\), and take all
subgroups to be closed. The following is the proposed determination of
the remaining interval in the classical bounds of \cite[\S8]{E04}.

\begin{Theo}\label{main}
With \(\NN=\{1,2,\dots\}\), one has
\[
\begin{split}
\Spec(\N)\cap(1/p,2/p)
={}&\left\{\frac1n:n\in\NN,\ \frac p2<n<p\right\}
\ \cup\ \left\{\frac1p+\frac1{p^s}:s\ge2\right\}\\
&{}\cup\left\{\frac3{2p},\ \frac{2p-1}{p^2}\right\}.
\end{split}
\]
\end{Theo}

The reciprocals and the sequence accumulating at \(1/p\) occur for
index-subgroups \cite{BS,BK}. Ershov constructed the point \(3/(2p)\)
in \cite{E04}. The extra point here is \(2/p-1/p^2\). Section~\ref{examples}
gives a direct construction of it, independent of the upper bound.
For instance, at \(p=5\) the proposed list is
\[
 \{1/4,\,1/3,\,3/10,\,9/25\}
 \ \cup\ \{1/5+5^{-s}:s\ge2\}.
\]

\subsubsection*{Plan of the proof.}
The commutator formula reduces the problem to two residue classes of depths.
We adapt the deformation argument of \cite[\S4]{E10} to put the subgroup in
affine form, with one exceptional case of dimension \(3/(2p)\).
In the affine case we choose the largest possible Frobenius power in the
linear coefficient. A limiting space of pairs of Laurent series records
the interaction between the translation and the linear coefficient.
We show that a missing residue of the latter forces a differential identity.
The Cartier operator then either raises the Frobenius power or singles out
the dimension \(2/p-1/p^2\).

\section{Depths and the Cartier operator}

Write \(F=\F((t))\), \(L=F^p=\F((t^p))\) and \(v=\ord_t\), with
\(v(0)=+\infty\). Put \(\dep(f)=v(f-t)-1\) and
\(I(H)=\{\dep(f):f\in H,\ f\ne\id\}\).
Since every filtration factor has order \(p\), the usual formula for
Hausdorff dimension \cite[Theorem 2.4]{BS} gives
\begin{equation}\label{density}
 \hd_{\N}H=\liminf_{n\to\infty}
 \frac{\log_p|H:H\cap\N_{n+1}|}{n}
 =\liminf_{n\to\infty}\frac{|I(H)\cap[1,n]|}{n}.
\end{equation}
In particular, both the depth set and the dimension are unchanged by
conjugation. The depth-\((i+j)\) coefficient of a commutator of elements
of depths \(i,j\) and leading coefficients \(\alpha,\beta\) is
\((j-i)\alpha\beta\), up to the order of the commutator. Here and below
the coefficient at depth \(n\) means that of \(t^{n+1}\) in the series.
This follows by subtracting the two composites to first order. Thus
\begin{equation}\label{addition}
 i,j\in I(H),\qquad i\not\equiv j\pmod p
 \quad\Longrightarrow\quad i+j\in I(H).
\end{equation}

We use a coordinate \(x=t^k\), where \(k\in\Z\) and \(p\nmid k\).
Even when \(k\) is negative, \(1,x,\ldots,x^{p-1}\) form an \(L\)-basis
of \(F\). Write
\[
 \partial=\frac1{k t^{k-1}}\frac{\dd}{\dd t},
 \qquad
 \CC_x\left(\sum_{\ell=0}^{p-1}x^\ell z_\ell^p\right)=z_{p-1}
 \quad(z_\ell\in F).
\]
Thus \(\CC_x\) is the Cartier operator on coefficients of differentials
in the basis \(\dd x\). In particular \(\CC_x(u^p w)=u\CC_x(w)\).

\begin{Lem}\label{Cartier}
If \(x(f)=f^k=A x+B\) with \(A\in L^\times,B\in L\), then
\[
 \CC_x(w(f))=A^{(p-1)/p}(\CC_xw)(f),
 \qquad \CC_x(Aw(f))=A(\CC_xw)(f).
\]
The fixed elements of \(\CC_x\) are precisely \(\partial u/u\) with
\(u\in F^\times\).
\end{Lem}
\begin{proof}
For the first identities expand \((Ax+B)^\ell\) and take the coefficient
of \(x^{p-1}\) over \(L\). For the last assertion, the monomial rule gives
\[
 \CC_t(k t^{k-1} w)=k t^{k-1}\CC_x(w).
\]
In the coordinate \(t\), \(\CC_t\) extracts the coefficients of
\(t^{pn-1}\) and places them at \(t^{n-1}\) for \(n\in\Z\).
Logarithmic derivatives of \(t\) and of \(1-c t^m\)
(\(m>0,\ c\in\F\)) are fixed by this rule, as is seen by geometric
expansion. Such factors and constants give every Laurent unit by successive
coefficient elimination. Conversely a fixed series has at worst a simple
pole. Remove its residue by a logarithmic derivative of \(t^a\).
For \(n\ge1\) in increasing order, remove the coefficient of \(t^{n-1}\)
by a logarithmic derivative of \(1-c t^n\) if \(p\nmid n\). If \(p\mid n\)
that coefficient already vanishes by fixedness. The product converges.
\end{proof}

\section{Constructions}\label{examples}

The subgroup \(t(1+t^n\F[[t^n]])\) has depths \(n\NN\).
For \(q=p^s\), the series \(t a^q+b^p\) with
\(a\in1+t\F[[t]]\), \(b\in t\F[[t]]\), form a subgroup with
depths \(q\NN\) and \(p\NN-1\). Closure follows by substitution.
A closed submonoid of a profinite group is a subgroup, as is seen in
each finite quotient.

For completeness, the fractional linear construction of \cite{E04}
uses series
\[
 f=\frac{At+B}{Ct+1},\qquad
 A\in1+t^p\F[[t^p]],\quad B\in t^p\F[[t^p]],\quad C\in\F[[t^p]].
\]
These series are closed under composition by substituting into the
coefficients and multiplying the two fractional linear matrices, then
normalising the bottom right entry. They form a compact set. The numerator
of \(f-t\) has three disjoint supports, giving precisely the positive depths
\(0,1,-1\bmod p\). The embedding \(f\mapsto f(t^2)^{1/2}\), with leading
term \(t\), doubles depths and gives dimension \(3/(2p)\).

\begin{Prop}\label{new}
There is a closed subgroup of \(\N\) of dimension \((2p-1)/p^2\).
\end{Prop}
\begin{proof}
On \(f=t a_f^p+b_f^p\), with \(a_f,b_f\) as above, put
\[
 D_f=\frac{a_f'}{a_f},\qquad
 \Psi_f=\CC_t(tD_f)+\frac{b_f'}{a_f}.
\]
For \(g=t c^p+d^p\), composition gives
\(a_{fg}=a_f(g)c\), \(b_{fg}=b_f(g)+a_f(g)d\).
Consequently \(D_{fg}=D_g+c^pD_f(g)\). Using \(tc^p=g-d^p\) and
Lemma~\ref{Cartier}, we obtain
\begin{align*}
 \CC_t(tD_{fg})&=\CC_t(tD_g)
 +c^{p-1}\big((\CC_t(tD_f))(g)-dD_f(g)\big),\\
 \frac{b_{fg}'}{a_{fg}}&=\frac{d'}c+
 c^{p-1}\left(\frac{b_f'}{a_f}(g)+dD_f(g)\right).
\end{align*}
Therefore
\begin{equation}\label{psi}
 \Psi_{fg}=\Psi_g+c^{p-1}\Psi_f(g),
\end{equation}
and \(\Psi_f=0\) defines a closed subgroup.

Write \(a_f=1+\sum_{i\ge1}a_i t^i\), \(b_f=\sum_{i\ge1}b_i t^i\).
For \(m\ge1\), the coefficient of \(t^{m-1}\) in \(\Psi_f\) is
\[
 -a_{pm-1}
 +\text{a polynomial in }a_1,\ldots,a_{pm-2},\ b_1,\ldots,b_m.
\]
Indeed the first term of \(\Psi_f\) reads the coefficient of \(t^{pm-2}\)
in \(a_f'/a_f\). Thus all \(b_i\) are free, as are all \(a_i\) with
\(i\not\equiv-1\bmod p\). Each forced coefficient depends only on earlier
depths, since \(b_m\) occurs at depth \(pm-1<p(pm-1)\).
The two free sets of depths have densities \(1/p\) and \((p-1)/p^2\).
\end{proof}

\section{Reduction to an affine subgroup}\label{reduction}

Let $H$ be a subgroup of the Nottingham group with
$1/p<\hd_{\N}H<2/p$. Put $I=I(H)$,
$I_a=\{i\in I:i\equiv a\pmod p\}$ and $S=\{a\in\F:I_a\ne\emptyset\}$.

\begin{Lem}
We have $|S|=1$, $|S|=p$, or there exists some $a$ such that $S=\{0, a\}$ or $S=\{0, a, -a\}$.
\end{Lem}
\begin{proof}
By \eqref{addition}, $S$ contains the sum of any two distinct members.
If it contains two distinct nonzero residues, rescale one to $1$.
Adding $1$ repeatedly to the other gives $-1$ and then $0$. If any
residue outside $\{0,1,-1\}$ occurs, adding $-1$ repeatedly gives $2$,
and adding $1$ repeatedly then gives every residue. This also shows
that a two-element $S$ must contain $0$.
\end{proof}

\begin{Lem}
Either there exists an integer $k$, such that the Hausdorff dimension is of the form $\frac{3}{pk}$ or $\frac{1}{k}$, or there exists an integer $a\not\equiv 0\pmod{p}$, such that $S=\{0, a\}$, and $I_a$ contains all integers $n$ with $n\equiv a\pmod{p}$ with finitely many exceptions.
\end{Lem}
\begin{proof}
Suppose that $|S|>2$. Let $g$ be the greatest common divisor of all elements of $I_0$. For every $a\neq 0$ we have $I_0+I_a\subseteq I_a$, hence, $I_a$ is invariant under addition of the numerical semigroup generated by $I_0$. A numerical semigroup is up to a finite number of exceptions equal to the set of all integers divisible by the greatest common divisor of all of its elements, hence, $I_a$ is either empty or it is the union of residue classes modulo $g$ with finitely many exceptions. 

By the previous lemma we see that $I_a\neq\emptyset$ implies $I_{-a}\neq\emptyset$. As $p$ is odd, we have $a\neq -a$, therefore $I_a+I_{-a}\subseteq I_0\subseteq \{n: n\equiv 0 \pmod{g}\}$, which implies that all elements in $I_a$ are in the same residue class modulo $g$. For any such $a$, the sums $I_a+I_{-a}$ therefore contain every sufficiently large multiple of $g$. We conclude that $I$ is up to finitely many exceptions the union of $|S|$ different residue classes modulo $g$, which yields one of the dimensions $\frac{3}{g}$ or $\frac{p}{g}$. As the residue class $0\pmod{g}$ is contained in the class $0\pmod{p}$, we have $p|g$, and setting $k=\frac{g}{p}$ our claim follows.

If $|S|=1$, then the dimension of $H$ is at most $\frac{1}{p}$, which was excluded.

If $|S|=2$, then $S=\{0, a\}$ for some $a\not\equiv 0\pmod{p}$. If $m\equiv a\pmod{p}$ satisfies $m\not\in I_a$, then the equation $x+y=m$ is unsolvable with $x\in I_0, y\in I_a$. Thus $I_a\cap[1,m]$ and $m-(I_0\cap[1,m])$ are disjoint subsets of
the integers in $[1,m)$ congruent to $a$, so $|I\cap[1,m]|\leq\lfloor m/p\rfloor$.
Infinitely many such $m$ would contradict \eqref{density}.
\end{proof}

\begin{Lem}
If the dimension of $H$ is neither $\frac{3}{2p}$ nor of the form
$\frac{1}{n}$, then $S=\{0,r\}$ for some $r\ne0$ and $H$ is conjugate
to a subgroup of
\[
 B=\{f\in\N:f(t)^k=t^k A_f+B_f,\ A_f,B_f\in L\},
 \quad 1\le k<p,\quad k\equiv-r\pmod p.
\]
\end{Lem}
\begin{proof}
In our interval the only value of the form $3/(pk)$ is $3/(2p)$.
Thus the previous lemma gives $S=\{0,r\}$ and $I_r$ contains every
sufficiently large integer congruent to $r$. By \eqref{density}, $I_0$
has positive lower density. All residue comparisons below are modulo $p$.

Call an index allowed if it is congruent to $0$ or $r$, and put
$P(f)=((f(t)/t)^k-1)/k$. Then $B$ consists of the series for which
$P(f)$ is supported on allowed indices. It is closed under composition
since substitution preserves $L$, and hence is a subgroup by compactness.
Since $p\nmid k$, successive coefficient comparison gives a bijection
$P:\N\to t\F[[t]]$. For $f\ne g$, the leading term of $P(f)-P(g)$
is that of $(f-g)/t$.

Suppose no conjugate of $H$ lies in $B$. Let $m$ be the least positive integer for which
some $f\in H$ of depth $d$ has $[t^{d+m}]P(f)\ne0$ at a forbidden
index $d+m$. Thus $p\nmid m$. If $m$ is unbounded over the conjugates
of $H$, take a convergent subsequence of conjugators along which
$m\to\infty$. Since conjugation preserves depth, for each $f\in H$
all forbidden coefficients of $P(f^g)$ vanish at the limiting conjugator
$g$. This gives $H^g\subseteq B$, a contradiction. We may therefore
replace $H$ by a conjugate with $m$ maximal.

For $d\in I$ put $\lambda_d=0$ if $d+m$ is allowed. If it is forbidden,
then for $f\in H$ of depth $d$ we have
\[
 [t^{d+m}]P(f)=\lambda_d [t^{d+1}]f
\]
with $\lambda_d$ independent of $f$. Indeed, for $f\in H\cap\N_d$,
delete the forbidden terms of $P(f)$ to obtain $P(b)$ with $b\in B$.
Then $f=bu$ with $u\in\N_{d+m}$, and the indicated coefficient is
$[t^{d+m+1}]u$. It is additive since the $B$-parts multiply in $B$
and $\N_{d+m}/\N_{d+m+1}$ is central modulo $\N_{d+m+1}$.
It vanishes on $H\cap\N_{d+1}$ by minimality of $m$, so it factors
through the leading coefficient in $\N_d/\N_{d+1}\simeq\F$.
If $d+m$ is allowed, the same factorisation gives $u\in\N_{d+m+1}$,
in agreement with the convention $\lambda_d=0$.

Take $i,j\in I$ with $i+j+m$ forbidden. Comparing commutators gives
\[
 (i-j)\lambda_{i+j}=(i-j+m)\lambda_i+(i-j-m)\lambda_j,
 \tag{*}\label{eq:residue-comparison}
\]
where the left side means zero if $i\equiv j$, even if $i+j\notin I$.
Indeed, take elements of depths $i,j$ with leading coefficient $1$
(by taking suitable powers) and write them as $b_1u_1,b_2u_2$ as above.
With $[f,g]=f^{-1}g^{-1}fg$, we have
\[
 [b_1u_1,b_2u_2]\equiv[b_1,b_2][u_1,b_2][b_1,u_2]
 \pmod{\N_{i+j+m+1}}.
\]
The last two factors are central modulo $\N_{i+j+m+1}$ and contribute
$(i+m-j)\lambda_i$ and $(i-j-m)\lambda_j$ at depth $i+j+m$.
Since $[b_1,b_2]\in B$, their sum is the coefficient of $P([b_1u_1,b_2u_2])$
at the forbidden index $i+j+m$. If $i\not\equiv j$, the commutator
has leading coefficient $i-j$ at depth $i+j$. Otherwise its depth is
greater than $i+j$, so minimality of $m$ makes this sum zero.

Taking $i,j\in I_0$ in \eqref{eq:residue-comparison} gives
$m(\lambda_i-\lambda_j)=0$ if $m$ is forbidden. If $m$ is allowed,
these coefficients are zero by definition. Thus $\lambda_d$ is
constant on $I_0$.

\begin{samepage}
Now let $f=t+u\in H$ have depth $d$ with $p\mid d$ and
$u=t^{d+1}+O(t^{d+2})$. Put $c^{-1}=t+\alpha t^{m+1}$ and $w=u\circ c$.
Since $c=t-\alpha t^{m+1}+O(t^{m+2})$, modulo $t^{d+m+2}$ we have
\begin{align*}
 w &\equiv u-(d+1)\alpha t^{d+m+1},\\
 f^c &= c^{-1}\circ(c+w)=c+w+\alpha(c+w)^{m+1}\\
     &= t+w+\underbrace{c+\alpha c^{m+1}-t}_{=0}
        +\alpha\sum_{i=1}^{m+1}\binom{m+1}{i}c^{m+1-i}w^i\\
     &\equiv t+w+(m+1)\alpha t^{d+m+1}\\
     &\equiv f+(m-d)\alpha t^{d+m+1}=f+m\alpha t^{d+m+1}.
\end{align*}
\end{samepage}
Conjugation by $c$ leaves all smaller offsets unchanged, by
$[\N_e,\N_m]\subseteq\N_{e+m}$ for every depth $e$.
Since $P$ preserves the leading term of differences after division by $t$,
taking $\alpha=-\lambda_d/m$ makes all the $\lambda_i$ on $I_0$ zero
simultaneously.
Write $H$ for this conjugate. By maximality of $m$ some
$\lambda_j\ne0$ remains on $I_r$, so $r+m$ is forbidden.
For $i\in I_0$ and $j\in I_r$, \eqref{eq:residue-comparison} now gives
\[
 \lambda_{i+j}=(1+m/r)\lambda_j.
\]
If $2r+m$ is forbidden, taking both depths in $I_r$ in
\eqref{eq:residue-comparison} forces constancy on $I_r$, contradicting
this recurrence since $p\nmid m$. As $2r+m\not\equiv r$, it remains
only to consider $m\equiv-2r$. Then $\lambda_{i+j}=-\lambda_j$.

We claim that for all sufficiently large $j,\ell\in I_r$,
\[
 \lambda_j\ne\lambda_\ell\quad\Longrightarrow\quad j+\ell+m\in I_0.
\]
Fix $i_0\in I_0$ with $i_0>m$. For large $j$, represent depth $j$ by
a commutator of elements of depths $i_0$ and $j-i_0\in I_r$, both
greater than $m$. Choose the leading coefficients so that the
commutator has leading coefficient $1$. For $f=t(1+U)$ and $g=t(1+V)$
of depths $a,b>m$, expansion gives
\[
 P([f,g])\equiv t(U'V-V'U)\pmod{t^{a+b+m+1}}.
\]
Indeed, $P(f)\equiv U\bmod t^{a+m+1}$, and similarly for $g$.
In $fg-gf$ each term beyond the bracket has depth at least
$a+b+\min(a,b)$, as does the correction from composing with $(gf)^{-1}$
on the left. Below offset $m$ the inputs have only allowed indices.
Equal residues give zero in the bracket and unequal ones give residue
$r$. Thus the chosen representatives at $j,\ell$ have only indices
congruent to $r$ below offset $m$. Their commutator vanishes through
depth $j+\ell+m-1$ and has coefficient $m(\lambda_j-\lambda_\ell)$
at depth $j+\ell+m\equiv0$, proving the claim.

Fix a sufficiently large $j$ with $\lambda_j\ne0$, possible by repeated
translation by $i_0$. For every large multiple $n$ of $p$, put
$\ell=n-m-j\in I_r$. At least one of $\lambda_\ell$ and
$\lambda_{\ell+i_0}=-\lambda_\ell$ differs from $\lambda_j$.
Thus $n$ or $n+i_0$ belongs to $I_0$. They cannot both belong, since
translation by $n+i_0$ would reverse the sign of $\lambda_j$ both
once and twice. Hence membership in $I_0$ eventually alternates along
each progression of multiples of $p$ with step $i_0$. This gives
$I_0$ density $1/(2p)$ and $\hd_\N H=1/p+1/(2p)=3/(2p)$, a contradiction.
\end{proof}

\section{Affine coordinates and the multiplier depths}\label{affine}

Continue with the two residue classes and \(H\) conjugate into \(B\).
Allow \(k\) to be any integer congruent to \(-r\bmod p\), and \(q=p^s\)
with \(s\ge1\). We choose a conjugate of \(H\) and such \(k,q\) for which
every \(f\in H\) has the form
\begin{equation}\label{form}
 \begin{gathered}
 x(f)=x A_f+B_f,\qquad x=t^k,\quad A_f=a_f^q,\\
 a_f\in1+t\F[[t]],\qquad B_f\in L,\quad v(B_f)>k .
 \end{gathered}
\end{equation}
Choose \(q\) as large as possible. Indeed, \(q=p\) is available and
\[
 \dep(f)=\min\{q v(a_f-1),\,v(B_f)-k\}.
\]
The two finite entries have distinct residues. Thus \(q\) divides every
element of the nonempty, conjugacy-invariant set \(I_0\), bounding \(q\).
The decomposition is unique since \(x\notin L\). Throughout,
\begin{equation}\label{law}
 a_{fg}=a_f(g)a_g,\qquad B_{fg}=B_f(g)+A_f(g)B_g.
\end{equation}
For \(u\in F\) and \(g\) of depth \(j\), we will repeatedly use
\[
 v(u(g)-u)\ge v(u)+j,\qquad
 v(u(g)-u)\ge v(u)+p j\quad(u\in L).
\]
The first inequality is an equality if \(p\nmid v(u)\). These statements
follow by expansion of Laurent monomials.

\begin{Lem}\label{lifts}
There is a constant \(C\) such that for every large \(j\equiv r\bmod p\)
there exists \(y_j\in H\) of depth \(j\) with \(v(a_{y_j}-1)\ge j-C\).
Every prescribed \(B\in L\) of sufficiently large valuation is \(B_y\)
for some \(y\in H\) satisfying \(v(a_y-1)\ge v(B)-k-C\).
Moreover, every large \(qn\in I_0\) is attained by an \(f\) in the
subgroup \(T=\{f\in H:B_f=0\}\).
\end{Lem}
\begin{proof}
Put \(\mu(f)=v(a_f-1)\). For \(f,g\) of depths \(i,j\),
\eqref{law} and comparison of \(fg\) with \(gf\) give
\begin{equation}\label{est}
 \mu((fg)(gf)^{-1})\ \ge\
 \min\{\mu(f)+j,\,\mu(g)+i\}.
\end{equation}
Indeed the difference of their multipliers before taking \(q\)-th powers
is
\[
 a_g(a_f(g)-a_f)-a_f(a_g(f)-a_g),
\]
whose order equals the order on the left of \eqref{est} by \eqref{law}.
Fix \(f\) of depth \(i\in I_0\). Starting from a finite set of sufficiently
large depths \(j\equiv r\) covering these depths modulo \(i\), iterate
commutation with \(f\). Each step increases the depth by exactly \(i\)
by \eqref{addition}, and \eqref{est} preserves the claimed bound if
\(C\ge i-\mu(f)\) and \(C\) covers the starting elements.

At each such depth we can prescribe the nonzero leading coefficient
by taking a power prime to \(p\). To correct \(B_y\) at valuation
\(k+j\), multiply on the left by such a lift \(b\) at depth \(j\).
By \eqref{law},
\[
 B_{by}-B_y=B_b(y)+(A_b(y)-1)B_y .
\]
The first summand has the prescribed leading coefficient at \(k+j\).
The second has valuation at least \(q(j-C)+v(B_y)>k+j\) for large \(j\),
since \(v(B_y)>k\). The bound on the multiplier persists under successive
corrections at increasing valuations, and the products converge.
Starting instead from an element of depth \(qn\), we may remove its
translation term entirely. Corrections start at depth \(j>qn\) with
\(\mu\ge j-C>n\) for large \(n\), leaving the leading multiplier unchanged.
\end{proof}

Let \(M=\{\mu(f):f\in T,\ f\ne\id\}\). By the lemma \(qM\) and \(I_0\)
agree outside a finite set. Label the residues of \(n\in M\) by
\(\ell\in\{0,\ldots,p-1\}\) when \(n\equiv \ell k\bmod p\). Let \(d\)
be the largest label occurring infinitely often.

\begin{Lem}\label{labels}
If \(d>0\), all labels \(0,\ldots,d-1\) occur cofinitely in their
respective progressions. The top label \(d\) occurs eventually in a
union of complete progressions modulo \(q\). In particular \(M\) is
eventually periodic modulo \(q\) when \(d>0\).
\end{Lem}
\begin{proof}
Take \(f\in T\) with \(\mu(f)=n\) sufficiently large, \(p\nmid n\).
For \(y_j\) as in Lemma~\ref{lifts}, the two terms in the multiplier
difference in \eqref{est} have orders \(n+j\) and at least
\(j-C+qn>n+j\), respectively. The commutator has depth \(qn+j\).
Removing its translation as in that lemma costs multiplier order
at least \(qn+j-C>n+j\). Thus \(n+j\in M\) for all large \(j\equiv-k\).
This proves the assertion about lower labels by descent.

For fixed \(m\in M\) and all sufficiently large \(n\in M\) prime to \(p\),
commuting two elements of \(T\) with multiplier orders \(n,m\) gives
\[
 n+qm\in M
\]
because the competing orders are \(n+qm\) and at least \(m+qn\).
The gcd of \(M\) is \(1\), since it contains all large multiples of \(p\)
and an integer prime to \(p\). Choose finitely many \(m\)'s with gcd \(1\).
Above a common threshold, addition of their \(q\)-multiples is
allowed, so a top label present there fills its progression modulo \(q\)
eventually. This proves the claim.
\end{proof}

\section{A limiting space of pairs}\label{limits}

The next construction uses additive spaces of Laurent series over \(\F\).
All limits are for the valuation topology. We use \(o(t^P)\) for a
quantity whose valuation minus \(P\) tends to \(+\infty\).

\subsubsection*{Convention on limits of sets.}
For sets in \(F^a\), \(a=1,2\), we can pass to a single subsequence
on which, for every \(m\ge1\), the sets of truncations in
\[
 (t^{-m}\F[[t]]/t^m\F[[t]])^a
\]
of points with coordinates of valuation at least \(-m\) are eventually
constant. This follows by diagonal selection on finite sets. The limit
consists of all limits of convergent choices along that subsequence.
Equivalently, each sufficiently large window of a limit point must belong
to the stabilised set for that window. For the converse, realise its
truncations in windows increasing sufficiently slowly along the chosen
subsequence. This description also proves closedness. In particular,
any finite collection of limit points can be represented simultaneously,
and a convergent choice along a further subsequence still gives a point
of the same limit. We only use sets containing zero.

Let \(P\to\infty\) through powers of \(p\). After the selection just
described let \(\mathcal V\subset L\times F\) be the limit of the sets
\begin{equation}\label{pair}
 \big\{(t^{-P} B_h,\ t^{-P}(a_h-1)):h\in H\big\}.
\end{equation}
Let \(W=\{w:(0,w)\in\mathcal V\}\). For \(f\in H\) set
\[
 \delta_f=\frac{\partial a_f}{a_f}.
\]

\begin{Lem}\label{graph}
The space \(\mathcal V\) is closed and \(\F\)-linear. Its first projection
is \(L\). There is an \(\F\)-linear map \(\theta:L\to F\) and a constant
\(C_1\) such that
\[
 (u,\theta(u))\in\mathcal V,\qquad v(\theta(u))\ge v(u)-C_1.
\]
The space \(W\) is invariant under substitution by each \(f\in H\), and
\begin{equation}\label{graphlaw}
 \theta\left(\frac{u(f)}{A_f}\right)
 \equiv\theta(u)(f)-\frac{u(f)}{A_f}\delta_f\pmod W.
\end{equation}
If \(d>0\), the valuations of nonzero elements of \(W\) are precisely
the integers in the eventual progressions of \(M\) modulo \(q\), extended
in both directions. If \(d=0\) every such valuation is divisible by \(p\).
\end{Lem}

\begin{proof}
A bounded choice in \eqref{pair} has \(v(B_h),v(a_h-1)\ge P-O(1)\),
so \(\dep(h)\ge P-O(1)\). For two such choices the substitution errors
in \eqref{law} and products of two small terms are \(o(t^P)\).
Multiplication therefore gives addition in the limit, which suffices for
\(\F\)-linearity. Apply Lemma~\ref{lifts} with \(B=t^P u\) for each
fixed \(u\in L\). The scaled second coordinates have valuation at least
\(v(u)-k-C\), hence have a convergent subsequence by compactness of
bounded balls. This proves the projection assertion with a uniform bound.
For each Laurent monomial \(t^{pm}\) choose one such lift in \(\mathcal V\),
and extend by linearity and convergent sums to get \(\theta\). The same
bound persists, and closedness gives the assertion for infinite sums.

If a sequence represents \((0,w)\), its translations have valuations
\(P+\epsilon_P\) with \(\epsilon_P\to+\infty\) (possibly infinite).
Removing them by Lemma~\ref{lifts} alters \(a_h\) by \(o(t^P)\).
For example, multiply on the left by corrections, so the multiplier of
the correction is evaluated on the original series without loss of
valuation. Thus \(W\) is also the limit obtained from pure multipliers in
\(T\). For \(w\ne0\) this forces \(P+v(w)\in M\) eventually. Conversely,
if \(P+n\in M\) eventually, choose such pure multipliers with coefficient
\(1\) at \(P+n\) and pass to a converging subsequence of their scaled
differences from \(1\). This gives a vector of valuation \(n\).
Lemma~\ref{labels} and \(q\mid P\) for large \(P\) give the stated
valuation description.

For the action, fix \(f\in H\), represent \((u,w)\) by \(h\), and put
\(z=f^{-1}hf\). Then \(fz=hf\) and \(\dep(z)=\dep(h)\).
For fixed \(b\in F\), the facts
\[
 (f/t)^P\longrightarrow 1,\qquad
 b(z)-b=(\partial b)(x(z)-x)+o(t^P)
\]
follow respectively from Frobenius and Laurent expansion to first order.
In particular \(b(z)-b=o(t^P)\) for \(b\in L\).
Use the identities
\[
 B_f(z)+A_f(z)B_z=B_h(f)+A_h(f)B_f,\qquad
 a_f(z)a_z=a_h(f)a_f.
\]
The first gives \(t^{-P}B_z\to u(f)/A_f\), as
\(A_h(f)-1=o(t^P)\). The second implies \(v(a_z-1)\ge P-O(1)\)
because \(v(a_f(z)-a_f)\ge P-O(1)\).
It follows that \(x(z)-x=B_z+o(t^P)\), and the second identity now gives
\[
 t^{-P}(a_z-1)\longrightarrow w(f)-\frac{u(f)}{A_f}\delta_f .
\]
Taking \(u=0\) gives invariance of \(W\), and using the section gives
\eqref{graphlaw}.
\end{proof}

\section{The shape of the multiplier space}\label{flag}

For \(-1\le j\le p-1\), write \(V_{-1}=0\) and
\(V_j=L+Lx+\cdots+Lx^j\) for \(j\ge0\).
The next step does not assume that \(W\) is linear over \(L\).

\begin{Lem}\label{shape}
One has \(W\subset V_d\). More precisely, there is a sequence
\(i\to\infty\) of multiples of \(q\) such that the limit \(W_*\) of
\(t^{-i}W\) exists and
\[
 V_{d-1}\subset W_* \subset V_d.
\]
If \(d>0\), the nonzero valuations in \(W_*\) are the same as in \(W\).
\end{Lem}
\begin{proof}
Let \(E=\Span_L\{\partial w:w\in W\}\). This is a finite-dimensional
\(L\)-space and is closed, since the coordinate projections for the
basis \(1,x,\dots,x^{p-1}\) are continuous. Its dimension is at least
\(d\). Indeed, when \(d>0\) choose a valuation in each label \(1,\dots,d\) in
\(W\) by Lemma~\ref{graph}. Differentiation shifts those valuations
by \(-k\), leaving \(d\) different residues. Elements of distinct
valuation residues modulo \(p\) are independent over \(L\).

Choose \(g_i\in T\) with depth \(i\to\infty\), \(q\mid i\).
Such elements exist by positivity of the lower density of \(I_0\)
and Lemma~\ref{lifts}. After passing to a subsequence, assume
\[
 t^{-i}(A_{g_i}-1)\longrightarrow U\in L^\times,
 \qquad t^{-i}W\longrightarrow W_* .
\]
Here \(v(U)=0\). The set \(W_*\) is a closed \(\F\)-space.
Its possible valuation labels lie in \(0,\ldots,d\). For \(d>0\)
the entire valuation set is preserved because it is periodic modulo
\(q\). More explicitly, every allowed valuation persists by compactness
after normalising the leading coefficient, and a nonzero limit has
eventually constant valuation.

We claim that
\begin{equation}\label{E}
 E\subset W_*,\qquad Ux\,\partial w\in W_*\quad(w\in W).
\end{equation}
Indeed, for \(z\in L^\times\) fixed choose \(h_i\) with \(B_{h_i}=t^i z\)
and \(v(a_{h_i}-1)\ge i+v(z)-k-C\) by Lemma~\ref{lifts}.
Then \(t^{-i}(x(h_i)-x)\to z\), whereas
\(t^{-i}(x(g_i)-x)\to Ux\).
Apply invariance of \(W\) to the differences
\(w(h_i)-w\) and \(w(g_i)-w\), divide by \(t^i\), and take first-order
limits. The first gives every \(z\partial w\) and the second gives
the other assertion of \eqref{E}.

The space \(E\) itself is invariant under \(H\), because
\(\partial(w(f))=A_f(\partial w)(f)\), with \(A_f\in L^\times\).
As \(E\) is \(L\)-linear and closed, the same differences with \(h_i\)
and \(z=1\) show that \(\partial E\subset E\).
The operator \(\partial\) on \(F\) is a single nilpotent Jordan block
over \(L\), as is seen in the basis \(x^\ell/\ell!\) for \(0\le\ell<p\).
Thus \(E=V_{e-1}\), where \(e=\dim_L E\). Also \(e\le p-1\) since
\(E\subset\partial F\). By \eqref{E} and the valuation labels of \(W_*\),
\(e\le d+1\).

If \(e=d+1\), then \(d\le p-2\) and \(V_d\subset W_*\).
Removing from any vector of \(W_*\) its components in \(V_d\)
shows that \(W_*=V_d\), since any nonzero remainder has a forbidden
valuation label. The second assertion of \eqref{E} would then give
\(xE\subset E\), impossible for \(E=V_d\) with \(d<p-1\).
We conclude that \(E=V_{d-1}\), whence \(W\subset V_d\) by differentiation.
Every \(t^{-i}W\) is also contained in \(V_d\), so the assertion follows
by closedness and \eqref{E}.
\end{proof}

\section{Maximality of the Frobenius power}\label{maximality}

We first exclude all \(d\le p-3\), including the case in which the only
eventual multiplier label is \(0\).

\begin{Prop}\label{bound}
One has \(d\ge p-2\).
\end{Prop}
\begin{proof}
Suppose \(d\le p-3\). Write \(\eta=\theta(1)\) and
\(R(u)=\theta(u)-u\eta\) for \(u\in L\).
Because \(W\subset V_d\) and \(V_d\) is \(L\)-linear,
subtracting \(u(f)\) times \eqref{graphlaw} at \(1\) from the equation
at \(u\) yields
\begin{equation}\label{Req}
 R(u(f)/A_f)\equiv R(u)(f)+u(f)R(1/A_f)\pmod{V_d}.
\end{equation}
Use \(f=h_i\) with \(B_{h_i}=t^i\) as in Lemma~\ref{shape}. Then
\(v(A_{h_i}-1)\ge qi-O(1)\) and
\(v(u(h_i)-u)\ge pi-O_u(1)\), since \(u\in L\).
As \(R(1)=0\) and \(R\) is additive with bounded valuation loss,
\[
 R(u(h_i)/A_{h_i})-R(u)=o(t^i),\qquad R(1/A_{h_i})=o(t^i).
\]
Subtract \(R(u)\) on both sides of \eqref{Req}, divide by \(t^i\in L\),
and take the limit. We get \(\partial R(u)\in V_d\), hence
\(R(u)\in V_{d+1}\) for every \(u\in L\).

Equation \eqref{graphlaw} at \(u=1\) now gives
\[
 \delta_f\equiv A_f\eta(f)-\eta\pmod{V_{d+1}}.
\]
Since \(d+1\le p-2\), \(\CC_x\) annihilates this error space. Put
\(\rho=\CC_x\eta\). Lemma~\ref{Cartier} gives the exact identity
\begin{equation}\label{cob}
 \delta_f=A_f\rho(f)-\rho\qquad(f\in H).
\end{equation}

We verify that \(\rho\) is a logarithmic derivative. Applying \(\CC_x\)
again shows that \(w=\rho-\CC_x\rho\) satisfies \(A_f w(f)=w\)
for all \(f\in H\). The substitutions \(h_i\) above give
\(\partial w=0\) by taking first-order limits, so \(w\in L\).
If \(w\ne0\), the pure substitutions \(g_i\) of depth \(i\) satisfy
\[
 v(w(g_i)-w)\ge v(w)+pi,\qquad
 v((A_{g_i}-1)w(g_i))=i+v(w).
\]
This contradicts invariance. Thus \(w=0\), and Lemma~\ref{Cartier}
gives \(\rho=\partial C/C\) with \(C\in F^\times\).

Normalise the leading coefficient of \(C\) to \(1\).
By \eqref{cob} and the chain rule,
\[
 a_f C/C(f)\in L
\]
because its logarithmic derivative is zero. Set
\(k'=k-qv(C)\equiv k\bmod p\) and \(x'=x C^{-q}\). Then
\[
 x'(f)=x'\left(a_f C/C(f)\right)^q+B_f C(f)^{-q}.
\]
The new multiplier belongs to \(F^{pq}\), and the translation belongs
to \(L\) and has valuation \(>k'\). Write \(x'=z^{k'}\) for the unique
\(z=t+O(t^2)\), possible also for negative \(k'\) since \(p\nmid k'\).
In the variable \(z\), substitution by the inverse change of variable
preserves \(L\) and \(F^{pq}\). We have obtained a conjugate satisfying
\eqref{form} with \(pq\), contradicting maximality.
\end{proof}

\begin{Prop}\label{high}
If \(q>p\) then \(M\) contains all sufficiently large positive integers.
\end{Prop}
\begin{proof}
By Proposition~\ref{bound} and Lemma~\ref{labels}, \(M\) contains
arbitrarily large \(n\) prime to \(p\). Fix one such \(n\), sufficiently
large as specified below, and \(f\in T\) with \(\mu(f)=n\). Thus
\(\dep(f)=qn\). The valuation bound on \(\theta\) gives for all \(u\in L\)
\[
 \begin{split}
 v\big(\theta(u(f)/A_f)-\theta(u)\big)&\ge v(u)+qn-C_1,\\
 v\big(\theta(u)(f)-\theta(u)\big)&\ge v(u)+qn-C_1.
 \end{split}
\]
Here we used \(v(u(f)/A_f-u)\ge v(u)+qn\).
Since \(v(\delta_f)=n-k\), equation \eqref{graphlaw} gives
\begin{equation}\label{approx}
 \text{for every }u\in L\text{ there exists }w_u\in W\text{ with }
 v(w_u-u\delta_f)\ge v(u)+qn-C_2 ,
\end{equation}
where \(C_2\) is independent of \(n,f,u\), for example
\(C_2=C_1+|k|+1\) with \(C_1\ge0\). Indeed, replacing \(u(f)/A_f\)
by \(u\) in the factor of \(\delta_f\) costs order at least
\(v(u)+qn+n-k\).

Take the sequence \(i\) of Lemma~\ref{shape} and substitute \(u=t^i z\)
in \eqref{approx}, with any fixed \(z\in L^\times\). By compactness of
bounded balls, a subsequence of \(t^{-i}w_u\) converges to some
\(w_z^*\in W_*\) satisfying
\[
 v(w_z^*-z\delta_f)\ \ge\ v(z)+qn-C_2 .
\]
The component of \(\delta_f\) in \(x^{p-1}L\) is exactly
\(x^{p-1}\delta_f^p\), since \(\CC_x(\delta_f)=\delta_f\).
Its valuation is
\[
 (p-1)k+p(n-k)=pn-k .
\]
We may and do choose \(n\) so large that \(pn-k<qn-C_2\). Therefore the
component of \(w_z^*\) in \(x^{p-1}L\) is nonzero, of valuation
\(v(z)+pn-k\). By Lemma~\ref{shape}, this forces \(d=p-1\).
The same lemma gives \(V_{p-2}\subset W_*\). Subtract the components
of \(w_z^*\) in \(V_{p-2}\) to see that \(v(z)+pn-k\) occurs as a
valuation in \(W_*\). As \(z\) varies, these integers run through
\emph{every} integer of label \(p-1\). The valuation assertions of
Lemmas~\ref{shape} and~\ref{graph} now give all progressions modulo \(q\)
in that label. The lower labels were already cofinite.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
The initial reductions account for the reciprocals and \(3/(2p)\).
In the affine case \(I_r\) contributes \(1/p\), and \(I_0\) differs only
finitely from \(qM\).
For \(q=p\), Lemma~\ref{labels} says each occurring infinite label is
cofinite in its progression. Proposition~\ref{bound} leaves \(d=p-2\)
or \(p-1\), giving dimensions
\[
 \frac1p+\frac{d+1}{p^2}=
 \frac{2p-1}{p^2}\quad\text{or}\quad\frac2p.
\]
The second is outside the open interval.
For \(q=p^s>p\), Proposition~\ref{high} gives dimension \(1/p+1/p^s\).
Section~\ref{examples} realises all listed values.
\end{proof}

\begin{Cor}
Combining Theorem~\ref{main} with the known results outside the interval,
the proposed full spectrum is
\[
 \left[0,\frac1p\right]\ \cup\
 \left\{\frac1n:n\ge1\right\}\ \cup\
 \left\{\frac1p+\frac1{p^s}:s\ge1\right\}\ \cup\
 \left\{\frac3p,\frac3{2p},\frac{2p-1}{p^2}\right\}.
\]
\end{Cor}
\begin{proof}
The initial interval is due to Barnea and Klopsch \cite{BK}.
For dimensions above \(2/p\), the argument at the beginning of
Section~\ref{reduction} leaves only reciprocals and \(3/p\), all realised
in Section~\ref{examples}. The endpoint \(2/p\) is realised there as well.
\end{proof}

\end{document}